\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage{mathtools,microtype,enumitem}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{xcolor,tikz}
\usetikzlibrary{cd}
\definecolor{linknavy}{RGB}{30,58,95}
\usepackage[colorlinks=true,linkcolor=linknavy,citecolor=linknavy,urlcolor=linknavy]{hyperref}
\hypersetup{pdftitle={Isospectral hyperbolic surfaces of genus three},
  pdfsubject={Isospectral nonisometric closed hyperbolic surfaces},
  pdfkeywords={isospectral surfaces, hyperbolic surfaces, triangle groups, Sunada's theorem, length spectrum}}
\definecolor{ink}{RGB}{44,62,82}
\definecolor{glue}{RGB}{168,78,34}
\definecolor{cu}{RGB}{156,38,48}
\definecolor{cv}{HTML}{2F5FA8}
\definecolor{cw}{RGB}{56,104,76}
\tikzset{
  horizon/.style={black!35,line width=.4pt},
  dark/.style={ink!16}, tileD/.style={glue!22}, tileDD/.style={glue!42},
  thinline/.style={ink!45,line width=.2pt}, edge/.style={ink!80,line width=.4pt},
  strong/.style={glue,line width=1.1pt},
  tile/.style={ink!9}, inner/.style={ink!75,line width=.45pt},
  spoke/.style={ink!35,line width=.25pt}, outer/.style={black,line width=.9pt},
  leader/.style={black!35,line width=.25pt},
  glued/.style={font=\fontsize{7}{7}\selectfont,text=glue,inner sep=0pt},
  bound/.style={glue,dashed,line width=.6pt}, tree/.style={ink,line width=.7pt},
  node/.style={ink}, root/.style={glue},
  cross/.style={glue,line width=1.3pt}, same/.style={cv,line width=1.9pt},
  samelab/.style={font=\scriptsize,text=cv,inner sep=0pt},
  curveu/.style={cu,line width=1.4pt}, curvev/.style={cv,line width=1.4pt},
  curveuv/.style={cw,line width=1.4pt}}
\tikzset{pt/.style={font=\scriptsize,inner sep=0pt},tl/.style={font=\footnotesize,inner sep=0pt},
  clab/.style={font=\small,inner sep=0pt},leaddot/.style={glue}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\T}{\mathsf{T}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\arccosh}{arccosh}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title{Isospectral hyperbolic surfaces of genus three}
\author{Kristoffer Josefsson}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Can two closed hyperbolic surfaces of small genus have the same Laplace spectrum without being
isometric? Examples are known in genus $4$ and in every higher genus. We construct a pair in
genus $3$, so that genus $2$ is the only genus for which the question remains. The two surfaces are
covers of degree $48$ of the triangle orbifold of type $(2,4,6)$, and each is glued from twelve
regular quadrilaterals with angles $\pi/3$. They are isospectral by Sunada's theorem. They are
distinguished by an elementary property of their fundamental groups: the first surface has a double
cover without closed geodesics shorter than $2\arccosh5$, and the second surface has no such double
cover. The reason is a pair of pants in the second surface with three short boundary geodesics,
which no double cover can unwrap simultaneously.

\end{abstract}

\section{Introduction}\label{sec:intro}

\begin{definition}\label{def:basic}
A \emph{closed hyperbolic surface} is a compact connected smooth surface with a smooth Riemannian
metric which is covered by the hyperbolic plane through a local isometry. The \emph{genus} of a
closed orientable surface is half its first rational Betti number. Two closed Riemannian manifolds
are \emph{isospectral} if their (nonnegative) Laplacians have the same spectrum with the same
eigenspace multiplicities. They are \emph{isometric} if there is a diffeomorphism between them
which preserves the metrics; it may reverse the orientation.
\end{definition}

These are the standard notions. Nonisometric isospectral hyperbolic surfaces were first constructed
by Vign\'eras~\cite{Vi78,Vi}, from quaternion algebras, and Sunada's method~\cite{Su} made many more
examples available. How small the genus of such surfaces can be is an old question. The genus of a
closed orientable hyperbolic surface is at least $2$. Buser~\cite[Theorem~1.2]{Bu86} obtained
genus $5$ and every genus from $7$ on, and Brooks and Tse~\cite{BT} obtained genus $4$ and $6$.
Buser's book~\cite[Chapter~12]{Bu} treats every genus from $4$ on, conjectures that there are no
examples of genus $2$, and leaves genus $3$ open~\cite[p.~332]{Bu}.
B\'erard~\cite[Section~IV and Section~VIII, Problem~3]{Be} also asks for examples of genus $2$ and $3$.
Linowitz and Voight~\cite[Theorem~B]{LV} show that the smallest genus which occurs for a certain class
of arithmetic groups without torsion is $6$. They do not know of a pair of genus $3$, and they have
reason to believe that there is none of genus $2$~\cite[Remark~3.9]{LV}. The survey of Lauret and
Linowitz~\cite{LL} also records that no pairs of genus $2$ or $3$ are known. Here we settle genus $3$.

\begin{theorem}\label{thm:main}
There are two closed orientable hyperbolic surfaces $X_1$ and $X_2$ of genus $3$ which are
isospectral and not isometric.
\end{theorem}

Since isometries may reverse the orientation, $X_1$ is not isometric to the mirror image of $X_2$
either.

\paragraph{The surfaces.}
The group $\Delta$ of orientation-preserving symmetries of the tessellation of the hyperbolic plane by
triangles with angles $\pi/2$, $\pi/4$, $\pi/6$ acts on two sets of $48$ elements, through the
permutations of Table~\ref{tab:perms}. The surfaces $X_1$ and $X_2$ are the quotients of the
hyperbolic plane by the stabilizers of a point in the two actions. Figure~\ref{fig:surfaces} shows
them as polygons with glued sides.

\paragraph{Outline of the proof.}
The proof has three parts.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt,topsep=3pt]
\item In both actions the nontrivial elements of $\Delta$ which fix a point of the hyperbolic plane
move every one of the $48$ elements. So the quotients are smooth closed surfaces, and the area
formula gives their genus (Section~\ref{sec:covers}).
\item Every element of $\Delta$ fixes equally many elements in the two actions. By Sunada's theorem
the surfaces are isospectral (Section~\ref{sec:sunada}).
\item The group $\pi_1(X_1)$ has a subgroup of index $2$ in which every nontrivial element has a trace
of absolute value at least $10$. In $\pi_1(X_2)$ there are elements $u$ and $v$ such that $u$, $v$ and
$uv$ have traces $\pm2\sqrt3$, $\pm2\sqrt3$ and $\pm8$, and every subgroup of index $2$ contains at
least one of the three. An isometry would lift to the hyperbolic plane and conjugate one fundamental
group into the other, preserving traces up to sign, which is impossible (Section~\ref{sec:noniso}).
\end{enumerate}
The only lengthy step is the statement about the subgroup of index $2$, since it concerns infinitely
many elements. In Section~\ref{sec:short} we reduce it to finitely many elements, by an argument on
the norms of matrices, and the remaining check uses only integers.

\paragraph{Formal verification.}
Theorem~\ref{thm:main} and its proof in Sections~\ref{sec:group}--\ref{sec:noniso} have been
verified in Lean~4,\footnote{Companion Lean~4 formalization at GitHub
(\href{https://github.com/kejace/isospectral}{kejace/isospectral}), with a supporting library
(\href{https://github.com/kejace/isospectral-core}{kejace/isospectral-core}).}
on top of the libraries Mathlib~\cite{Ma} and TauCeti~\cite{TC}. The verification uses only the
standard foundational axioms (propositional extensionality, classical choice and quotient soundness),
with no unproved placeholders and no trusted external evaluation. The figures, the
description of the surfaces as glued polygons in Section~\ref{sec:covers}, the numbers of elements
found in the searches and the fact that the bound of Proposition~\ref{prop:long} is attained, the
geometric descriptions of the double cover and of the three geodesics in Section~\ref{sec:noniso},
and Remark~\ref{rem:more} are not part of the formalization, and the proof of
Theorem~\ref{thm:main} does not use them.

\paragraph{Relation to earlier work.}
The isospectral surfaces of genus two and three of Barden and Kang~\cite{BK} have variable curvature.
Brooks and Tse~\cite{BT} also describe a pair of genus $3$; as they point out, its members are
isometric if the curvature is constant. By contrast, Klein's quartic, a hyperbolic surface of
genus $3$, is determined by its spectrum according to a recent preprint of Katz and
McReynolds~\cite[Corollary~1.4]{KM}.

\section{The triangle group}\label{sec:group}

\subsection{Generators}

Let $x$ and $y$ be the elements
\[
x=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
y=\frac12\begin{pmatrix}\sqrt2&1+\sqrt3\\1-\sqrt3&\sqrt2\end{pmatrix}
\]
of $\SL_2(\R)$, and let $G$ be the group which they generate. A computation gives
\[
x^2=y^4=(xy)^6=-1,\qquad \tr x=0,\quad \tr y=\sqrt2,\quad \tr xy=-\sqrt3 .
\]
The image $\Delta$ of $G$ in $\PSL_2(\R)$ acts on the hyperbolic plane $\HH$.

\begin{proposition}\label{prop:triangle}
$\Delta$ is conjugate in $\PGL_2(\R)$ to the group of orientation-preserving elements in the group
generated by the reflections in the sides of a hyperbolic triangle with angles
$\pi/2$, $\pi/4$, $\pi/6$. It is discrete, $\HH/\Delta$ is compact of area $\pi/6$, and
\[
\Delta=\langle x,y\mid x^2,\ y^4,\ (xy)^6\rangle .
\]
\end{proposition}

\begin{proof}
Take a triangle with these angles. The corresponding group is discrete with compact quotient, it is
generated by rotations about two vertices with the stated relations, and the quotient has twice the
area of the triangle, that is,
\[
2\pi\Bigl(1-\frac12-\frac14-\frac16\Bigr)=\frac\pi6 .
\]
These are standard facts about hyperbolic triangle groups~\cite[Section~10.6]{Bea}. With suitable signs, the two rotations are
represented by matrices $X,Y$ of determinant $1$ with
\[
\tr X=0,\qquad \tr Y=\sqrt2,\qquad \tr XY=-\sqrt3 .
\]
It remains to see that such a pair is conjugate to $(x,y)$ in $\GL_2(\R)$. By the three trace
conditions, the matrix
\[
W=Y-\frac{\sqrt2}2+\frac{1-\sqrt3}2\,X
\]
has determinant $0$. Let $e\ne0$ be a vector with $We=0$. Since $X^2=-1$, the matrix $X$ has no real
eigenvectors, so $e$ and $-Xe$ form a basis. In this basis $X$ has the
matrix $x$. The first column of the matrix of $Y$ is given by $We=0$, and the second one then follows
from the values of $\tr Y$ and $\tr XY$, so $Y$ has the matrix $y$.
\end{proof}

\begin{figure}[t]
\centering
\begin{minipage}[c]{.53\textwidth}\centering\input{figures/fig_tiling}\end{minipage}\hfill
\begin{minipage}[c]{.44\textwidth}\centering% Generated by make_figures.py from Table 1. Do not edit by hand.
\begin{tikzpicture}[scale=5.4,]
\fill[tile] (-0.3660,0.3660) .. controls (-0.3018,0.1262) and (-0.3018,-0.1262) .. (-0.3660,-0.3660) .. controls (-0.1262,-0.3018) and (0.1262,-0.3018) .. (0.3660,-0.3660) .. controls (0.3018,-0.1262) and (0.3018,0.1262) .. (0.3660,0.3660) .. controls (0.1262,0.3018) and (-0.1262,0.3018) .. (-0.3660,0.3660) -- cycle;
\fill[tileD] (0.0000,0.0000) -- (-0.3660,0.3660) .. controls (-0.3018,0.1262) and (-0.3018,-0.1262) .. (-0.3660,-0.3660) -- (0.0000,0.0000) -- cycle;
\fill[tileDD] (0.0000,0.0000) -- (-0.3178,-0.0000) .. controls (-0.3178,-0.1236) and (-0.3340,-0.2466) .. (-0.3660,-0.3660) -- (0.0000,0.0000) -- cycle;
\draw[edge] (0.0000,0.0000) -- (-0.3660,0.3660);
\node[tl] at (-0.1696,0.0000) {$D$};
\draw[edge] (0.0000,0.0000) -- (-0.3660,-0.3660);
\node[tl] at (-0.0000,-0.1696) {$yD$};
\draw[edge] (0.0000,0.0000) -- (0.3660,-0.3660);
\node[tl] at (0.1696,-0.0000) {$y^2D$};
\draw[edge] (0.0000,0.0000) -- (0.3660,0.3660);
\node[tl] at (0.0000,0.1696) {$y^3D$};
\draw[strong] (-0.3660,0.3660) .. controls (-0.3018,0.1262) and (-0.3018,-0.1262) .. (-0.3660,-0.3660) .. controls (-0.1262,-0.3018) and (0.1262,-0.3018) .. (0.3660,-0.3660) .. controls (0.3018,-0.1262) and (0.3018,0.1262) .. (0.3660,0.3660) .. controls (0.1262,0.3018) and (-0.1262,0.3018) .. (-0.3660,0.3660) -- cycle;
\fill[tileD,opacity=.5] (-0.5774,-0.0000) .. controls (-0.4760,-0.1013) and (-0.4031,-0.2276) .. (-0.3660,-0.3660) .. controls (-0.3018,-0.1262) and (-0.3018,0.1262) .. (-0.3660,0.3660) .. controls (-0.4031,0.2276) and (-0.4760,0.1013) .. (-0.5774,-0.0000) -- cycle;
\draw[edge] (-0.3660,-0.3660) .. controls (-0.4031,-0.2276) and (-0.4760,-0.1013) .. (-0.5774,-0.0000) .. controls (-0.4760,0.1013) and (-0.4031,0.2276) .. (-0.3660,0.3660);
\node[tl] at (-0.4702,0.0000) {$xD$};
\fill[black] (0.0000,0.0000) circle[radius=0.009];
\fill[black] (-0.3660,0.3660) circle[radius=0.009];
\fill[black] (-0.3660,-0.3660) circle[radius=0.009];
\fill[black] (-0.3178,-0.0000) circle[radius=0.009];
\end{tikzpicture}%
\end{minipage}
\caption{Left: the hyperbolic plane tessellated by triangles with angles $\pi/2$, $\pi/4$, $\pi/6$, in
the disc model. $\Delta$ consists of the symmetries which preserve the orientation and hence the
shading. The marked points are centres of rotations in $\Delta$ of orders $2$, $4$ and $6$. Right: the
two marked triangles form a fundamental domain $D$ of $\Delta$. The rotation $x$ of order $2$ carries
$D$ across its outer side, and the four images of $D$ under the powers of $y$ form a regular
quadrilateral with angles $\pi/3$.}\label{fig:tiling}
\end{figure}

Figure~\ref{fig:tiling} shows the tessellation and a fundamental domain $D$ of $\Delta$ which we shall
use to draw the surfaces.

\subsection{Integral coordinates}

Put
\[
\sigma=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
\tau=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
\]
and write a matrix as $g=a+bx+c\sigma+d\tau$. Then
\begin{equation}\label{eq:coords}
\det g=a^2+b^2-c^2-d^2,\qquad \tr g=2a,\qquad \norm g^2=2(a^2+b^2+c^2+d^2),
\end{equation}
where $\norm g^2$ is the sum of the squares of the entries. If $\det g=1$, then
$\norm g^2=2\cosh d(i,gi)$, so the norm measures how far $g$ moves the point $i$.

\begin{lemma}\label{lem:coords}
For every $g\in G$ there are integers $p,q,r,s$ such that $2(a,b,c,d)$ is one of
\[
(p,\sqrt6q,\sqrt2r,\sqrt3s),\quad(\sqrt2p,\sqrt3q,r,\sqrt6s),\quad
(\sqrt3p,\sqrt2q,\sqrt6r,s),\quad(\sqrt6p,q,\sqrt3r,\sqrt2s).
\]
In particular $(\tr g)^2$ is an integer. For every $C$ there are only finitely many $g\in G$ with
$\norm g\le C$.
\end{lemma}

\begin{proof}
The identity has the coordinates $p=2$, $q=r=s=0$ of the first type. We show that right multiplication
by $x$ and by $y$ preserves the set of matrices of the four types and of determinant $1$. This is
enough, because $x^{-1}=x^3$ and $y^{-1}=y^7$.

Since $\sigma x=-\tau$ and $\tau x=\sigma$, right multiplication by $x$ is
\[
(a,b,c,d)\longmapsto(-b,\,a,\,d,\,-c).
\]
It exchanges the first type with the fourth and the second with the third. Next,
$y=\frac12(\sqrt2+\sqrt3\,x+\sigma)$, and right multiplication by $y$ is
\[
(a,b,c,d)\longmapsto\tfrac12\bigl(\sqrt2a-\sqrt3b+c,\ \sqrt2b+\sqrt3a+d,\
\sqrt2c+\sqrt3d+a,\ \sqrt2d-\sqrt3c+b\bigr).
\]
If $g$ is of the first type, then $gy$ is of the second type with the coordinates
\[
\frac{p-3q+r}2,\qquad\frac{p+2q+s}2,\qquad\frac{p+2r+3s}2,\qquad\frac{q-r+s}2 .
\]
These are integers if $p+s$ and $p+q+r$ are even. The condition $\det g=1$ reads
\[
p^2+6q^2-2r^2-3s^2=4,
\]
so $p\equiv s$ modulo $2$. If $p$ and $s$ are even, then $6q^2-2r^2$ is divisible by $4$, and $q+r$ is
even. If $p$ and $s$ are odd, then $p^2-3s^2\equiv-2$ modulo $8$, hence $3q^2-r^2\equiv3$ modulo $4$,
and $q+r$ is odd. In both cases $p+q+r$ is even. The other three types are treated in the same way;
right multiplication by $y$ exchanges the first type with the second and the third with the fourth.

The square of $\tr g=2a$ is $p^2$, $2p^2$, $3p^2$ or $6p^2$. Finally, by~\eqref{eq:coords},
$2\norm g^2$ is a positive definite quadratic form with integral coefficients in $p,q,r,s$ for each of
the four types, so it takes values below a given bound only finitely often.
\end{proof}

\section{The two surfaces}\label{sec:covers}

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{2.7pt}
\begin{tabular}{@{}ll@{\quad}*{24}{r}@{}}
\toprule
$\Omega_1$&$x$&1&0&4&6&2&8&3&11&5&14&15&7&18&19&9&10&22&23&12&13&27&29&16&17\\
&&31&33&30&20&37&21&26&24&41&25&42&38&43&28&35&46&47&32&34&36&45&44&39&40\\
&$y$&2&3&5&7&6&9&10&12&13&0&16&17&1&20&19&21&4&24&25&26&28&30&31&18\\
&&32&34&35&36&8&38&39&40&11&27&23&14&44&41&45&15&46&47&29&37&33&42&22&43\\
\midrule
$\Omega_2$&$x$&1&0&4&6&2&8&3&11&5&14&15&7&18&19&9&10&22&23&12&13&24&28&16&17\\
&&20&31&33&35&21&37&39&25&41&26&36&27&34&29&45&30&46&32&43&42&47&38&40&44\\
&$y$&2&3&5&7&6&9&10&12&13&0&16&17&1&20&19&21&4&24&25&26&27&29&28&18\\
&&30&32&34&8&36&38&11&40&23&42&14&37&43&44&15&35&33&46&31&22&39&41&47&45\\
\bottomrule
\end{tabular}
\caption{The actions on $\Omega_1$ and $\Omega_2$. For each generator the first row lists the images
of $0,\dots,23$ and the second row those of $24,\dots,47$. The group acts from the right, so a word
is read from left to right: $\omega\cdot xy=(\omega\cdot x)\cdot y$.}\label{tab:perms}
\end{table}

\begin{definition}\label{def:sheets}
Let $\Omega_1$ and $\Omega_2$ be two copies of the set $\{0,1,\dots,47\}$, whose elements we call
\emph{sheets}, with the permutations $x$ and $y$ of Table~\ref{tab:perms}. Let
$\Gamma_1\subset\Delta$ be the stabilizer of the sheet $0\in\Omega_1$ and $\Gamma_2\subset\Delta$ the
stabilizer of the sheet $22\in\Omega_2$, and put
\[
X_1=\HH/\Gamma_1,\qquad X_2=\HH/\Gamma_2 .
\]
\end{definition}

In both halves of the table $x$ is an involution, $y^4$ is trivial and $(xy)^6$ is trivial. By the
presentation in Proposition~\ref{prop:triangle}, the table therefore defines right actions of $\Delta$
on $\Omega_1$ and $\Omega_2$, and $G$ acts through $\Delta$. Both actions are transitive, so
$\Gamma_1$ and $\Gamma_2$ have index $48$ in $\Delta$, and another choice of the sheet gives an
isometric surface.

\begin{proposition}\label{prop:free}
If $g\in G$ fixes a sheet of $\Omega_1$ or of $\Omega_2$, then $g=\pm1$ or $(\tr g)^2\ge5$.
\end{proposition}

The proof is given in Section~\ref{sec:short}. A matrix in $\SL_2(\R)$ which fixes a point of $\HH$
satisfies $(\tr g)^2\le4$, so $\Gamma_1$ and $\Gamma_2$ act freely on $\HH$.

\begin{proposition}\label{prop:genus}
$X_1$ and $X_2$ are closed orientable hyperbolic surfaces of genus $3$.
\end{proposition}

\begin{proof}
The group $\Gamma_i$ is discrete and acts freely by orientation-preserving isometries, so $X_i$ is an
orientable hyperbolic surface. It is compact, because $\Gamma_i$ has finite index in $\Delta$ and
$\HH/\Delta$ is compact. Its area is
\[
48\cdot\frac\pi6=8\pi ,
\]
and the area of a closed orientable hyperbolic surface of genus $g$ is $4\pi(g-1)$. Hence $g=3$.
\end{proof}

\paragraph{The surfaces as glued polygons.}
Let $D$ be the fundamental domain of $\Delta$ in Figure~\ref{fig:tiling}, and let $\omega$ be the sheet
whose stabilizer is $\Gamma_i$. We give the tile $gD$ the label $\omega\cdot g$. Two tiles have the
same label exactly when an element of $\Gamma_i$ carries one to the other, so $X_i$ consists of $48$
tiles, one for each sheet. The tile with label $\omega'$ has the tiles $\omega'\cdot y^{\pm1}$ next to
it in its quadrilateral, and the tile $\omega'\cdot x$ across its outer side. Thus $X_i$ is glued from
$12$ regular quadrilaterals, one for each cycle of $y$. Six of them meet at each vertex, since the
cycles of $xy$ have length $6$. There are $8$ vertices and $24$ edges, and
\[
8-24+12=-4
\]
is indeed the Euler characteristic of a surface of genus $3$. Figure~\ref{fig:surfaces} shows the
quadrilaterals of each surface, laid out in the plane, and the sides which remain to be glued.

\begin{figure}[t]
\centering
\begin{minipage}[t]{.495\textwidth}\centering\input{figures/fig_X1}

\smallskip
$X_1$\end{minipage}\hfill
\begin{minipage}[t]{.495\textwidth}\centering\input{figures/fig_X2}

\smallskip
$X_2$\end{minipage}
\caption{The two surfaces. Each polygon consists of $12$ quadrilaterals, divided into the $48$ tiles
with their labels from Table~\ref{tab:perms}. The number outside the polygon is the label of the tile
to whose outer side the side is glued: the side of the tile $\omega$ is glued to the side of
$\omega\cdot x$, compatibly with the orientation.}\label{fig:surfaces}
\end{figure}

\section{The surfaces are isospectral}\label{sec:sunada}

\begin{definition}\label{def:almost}
Two subgroups $K_1$ and $K_2$ of a finite group $Q$ are \emph{almost conjugate} if every conjugacy
class of $Q$ meets them in the same number of elements. Equivalently, every element of $Q$ fixes
equally many cosets of $K_1$ and of $K_2$.
\end{definition}

The condition comes from number theory, where it goes back to Gassmann and describes number fields with
the same zeta function. Sunada~\cite[Theorem~1]{Su} carried it over to Riemannian coverings. Such
subgroups are also called Gassmann equivalent~\cite[Section~11.1]{Bu}.

\begin{theorem}[Sunada~{\cite[Theorem~1]{Su}}; see also~{\cite[Theorem~11.1.2]{Bu}}]\label{thm:sunada}
Let a finite group $Q$ act by isometries on a closed Riemannian manifold $M$, and let $K_1$ and $K_2$
be almost conjugate subgroups of $Q$ which act freely on $M$. Then $M/K_1$ and $M/K_2$ are isospectral.
\end{theorem}

Sunada states the theorem for groups $Q$ which act freely. His proof compares the functions on $M$
which are invariant under $K_1$ and under $K_2$, so only these two subgroups have to act freely. We
need this generality, because the group $Q$ below has elements with fixed points.

\begin{proposition}\label{prop:gassmann}
Every element of $\Delta$ fixes equally many sheets of $\Omega_1$ and of $\Omega_2$.
\end{proposition}

\begin{proof}
Let $\Delta$ act on $\Omega_1\times\Omega_2$ by
$(\omega,\omega')\cdot g=(\omega\cdot g,\omega'\cdot g)$, and put
\[
J=\{0,\,4,\,10,\,11,\,15,\,21,\,33,\,37,\,39,\,40\}\subset\Omega_2 .
\]
Let $M$ be the matrix with rows indexed by $\Omega_1$ and columns by $\Omega_2$ whose entry
$M_{\omega,\omega'}$ is $1$ if $(\omega,\omega')$ lies in the orbit of $(0,j)$ for some $j\in J$, and
$0$ otherwise. By construction
\begin{equation}\label{eq:invariance}
M_{\omega\cdot g,\,\omega'\cdot g}=M_{\omega,\omega'}\qquad\text{for all }g\in\Delta .
\end{equation}
The set $J$ is chosen such that $M$ is invertible; it is already invertible modulo the prime $53$. Let
$P_1(g)$ and $P_2(g)$ be the permutation matrices of $g$ on the two sets. Then~\eqref{eq:invariance}
says that
\[
P_1(g)\,M=M\,P_2(g),
\]
so $P_1(g)$ and $P_2(g)$ are conjugate and have the same trace. The traces are the numbers of fixed
sheets.
\end{proof}

\begin{proposition}\label{prop:isospectral}
$X_1$ and $X_2$ are isospectral.
\end{proposition}

\begin{proof}
Let $N\subset\Delta$ be the subgroup of the elements which fix all sheets of $\Omega_1$ and of
$\Omega_2$. It is normal of finite index and contained in $\Gamma_1$, so it acts freely on $\HH$, and
$\widetilde X=\HH/N$ is a closed hyperbolic surface on which the finite group $Q=\Delta/N$ acts by
isometries. The subgroups $K_i=\Gamma_i/N$ of $Q$ act freely on $\widetilde X$ with quotients
$\widetilde X/K_i=X_i$:
\[
\begin{tikzcd}[column sep=large,row sep=small]
&\widetilde X\arrow[dl,"K_1"']\arrow[dr,"K_2"]\arrow[dd,"Q"]&\\
X_1\arrow[dr,"48"']&&X_2\arrow[dl,"48"]\\
&\HH/\Delta&
\end{tikzcd}
\]
Here $48$ is the number of sheets. The action of $Q$ on $\Omega_i$ is transitive, and $K_i$ is the
stabilizer of a sheet, so $\Omega_i$ is the set of cosets of $K_i$ in $Q$. By
Proposition~\ref{prop:gassmann} every element of $Q$ fixes equally many cosets of $K_1$ and of $K_2$.
Thus $K_1$ and $K_2$ are almost conjugate, and Theorem~\ref{thm:sunada} applies with $M=\widetilde X$.
\end{proof}

\section{Short elements which fix a sheet}\label{sec:short}

In this section $\Omega$ is a finite set on which $G$ acts from the right through $\Delta$. We want to
show that no elements of $G$ with small trace fix a point of $\Omega$, apart from $\pm1$. Since a
bound on the trace does not by itself restrict to finitely many elements of $G$, we first show that it
is enough to consider elements of bounded norm. We use that $\norm{gh}\le\norm g\,\norm h$, and that
$\norm{g^{-1}}=\norm g$ when $\det g=1$.

The first lemma says that a matrix whose norm cannot be lowered by one of four steps is small. The
second says that every matrix has a conjugate whose norm is controlled by its trace.

\begin{lemma}\label{lem:descent}
Let $g\in\SL_2(\R)$, and suppose that $\norm g\le\norm{gs}$ for $s=y,\ y^3,\ xy,\ xy^3$. Then
$\norm g^4\le8$.
\end{lemma}

\begin{proof}
Write
\[
g^\T g=\begin{pmatrix}\frac{t+u}2&w\\[2pt]w&\frac{t-u}2\end{pmatrix},\qquad t=\norm g^2 .
\]
Since $\det g^\T g=1$, we have
\begin{equation}\label{eq:tuw}
t^2=4+u^2+4w^2 .
\end{equation}
For every $s$ we have $\norm{gs}^2=\tr(g^\T g\,ss^\T)$. A computation gives
\[
yy^\T=\frac12\begin{pmatrix}3+\sqrt3&\sqrt2\\\sqrt2&3-\sqrt3\end{pmatrix},
\]
and for $s=y^3$ the off-diagonal entries change their sign, while passing from $s$ to $xs$ exchanges
the diagonal entries and changes the sign of the others. Therefore
\[
\norm{gs}^2=\frac12\bigl(3t\pm\sqrt3\,u\pm2\sqrt2\,w\bigr),
\]
and the four choices of $s$ give the four choices of the signs. The hypothesis says that all four
numbers are at least $t$, that is,
\[
\sqrt3\,\abs u+2\sqrt2\,\abs w\le t .
\]
We square this inequality, omit the mixed term on the left, and use~\eqref{eq:tuw}:
\[
3u^2+8w^2\le t^2=4+u^2+4w^2 .
\]
Hence $2u^2+4w^2\le4$. So $u^2+4w^2\le4$, and~\eqref{eq:tuw} gives $t^2\le8$.
\end{proof}

\begin{lemma}\label{lem:balance}
Every $g\in\SL_2(\R)$ has a conjugate $k^{-1}gk$, with $k\in\SL_2(\R)$, such that
\[
\norm{k^{-1}gk}^2\le\max\bigl((\tr g)^2-1,\,2\bigr).
\]
\end{lemma}

\begin{proof}
Let $g=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$. Since $ad=1+bc$,
\begin{equation}\label{eq:normtrace}
\norm g^2=(a+d)^2-2ad+b^2+c^2=(\tr g)^2-2+(b-c)^2 ,
\end{equation}
so we have to make $b-c$ small. Conjugation by a diagonal matrix in $\SL_2(\R)$ replaces $(b,c)$ by
$(\lambda b,\lambda^{-1}c)$ for any $\lambda>0$ that we like and leaves $a$ and $d$ unchanged.

\textbf{Case $bc>0$.} We choose $\lambda$ such that the two new entries are equal, and
$\norm{k^{-1}gk}^2=(\tr g)^2-2$.

\textbf{Case $bc=0$.} One of the two entries is $0$, and we choose $\lambda$ such that the other has
absolute value at most $1$. Then $\norm{k^{-1}gk}^2\le(\tr g)^2-1$.

\textbf{Case $bc<0$.} Then $c\ne0$, and conjugation by an upper triangular unipotent matrix makes the
two diagonal entries equal. It does not change $c$. If the new $b$ satisfies $bc\ge0$, we are in one of
the first two cases. Otherwise we choose $\lambda$ such that $b=-c$. Then $a=d$ and
$a^2+b^2=ad-bc=1$, so $\norm{k^{-1}gk}^2=2a^2+2b^2=2$.
\end{proof}

\begin{proposition}\label{prop:short}
Let $T\ge4$ be an integer. Suppose that every $g\in G$ with $\norm g^2\le8(T-2)$ which fixes a point of
$\Omega$ satisfies $g=\pm1$ or $(\tr g)^2\ge T$. Then the same holds for every $g\in G$ which fixes a
point of $\Omega$.
\end{proposition}

\begin{proof}
Let $g\in G$ fix a point of $\Omega$, and suppose that $(\tr g)^2<T$. We show that $g=\pm1$.

\textbf{Step~1: a short conjugate in $\SL_2(\R)$.} By Lemma~\ref{lem:coords} $(\tr g)^2$ is an integer,
so $(\tr g)^2\le T-1$. Lemma~\ref{lem:balance} gives $k\in\SL_2(\R)$ with
\[
\norm{k^{-1}gk}^2\le T-2 .
\]

\textbf{Step~2: an approximation of $k$ in $G$.} By the finiteness statement of
Lemma~\ref{lem:coords}, the function $h\mapsto\norm{k^{-1}h}$ attains its minimum on $G$. Let $h$ be an
element where it does, and put $r=k^{-1}h$. Then $\norm r\le\norm{rs}$ for all $s\in G$, and
Lemma~\ref{lem:descent} gives $\norm r^4\le8$.

\textbf{Step~3: a short conjugate in $G$.} We have $h^{-1}gh=r^{-1}(k^{-1}gk)r$, and therefore
\[
\norm{h^{-1}gh}^2\le\norm r^4\,\norm{k^{-1}gk}^2\le8(T-2).
\]
The element $h^{-1}gh$ of $G$ fixes a point of $\Omega$ and has the same trace as $g$. By hypothesis it
is $\pm1$, and so $g=\pm1$.
\end{proof}

\paragraph{The finite search.}
For given $T$ the hypothesis of Proposition~\ref{prop:short} is a statement about finitely many
elements. They can be listed without gaps as follows. Two elements $g$ and $gx$ have the same norm. We
join $g$ to $gs$ for $s=y,y^3,xy,xy^3$. By Lemma~\ref{lem:descent}, every $g$ with $\norm g^4>8$ has a
neighbour of smaller norm, and the coordinates of Lemma~\ref{lem:coords} show that the elements with
$\norm g^4\le8$ are only $\pm1$ and $\pm x$. Being neighbours is a symmetric
relation up to sign and up to right multiplication by $x$, since $y^{-1}=-y^3$ and $x^{-1}=-x$. So a
search which starts at $1$ and moves to neighbours of larger norm, up to the bound, meets every element
of norm at most the bound, up to sign and up to right multiplication by $x$. For each element $g$ which
it meets, both $g$ and $gx$ are tested. In fact, every element other than $\pm1$ and $\pm x$ has a strictly shorter
neighbour of least norm, so in the search from $1$ it is enough to expand a neighbour $c$ of $g$ only
when $g$ attains the least norm among the neighbours of $c$. The search is carried out with the
integers $p,q,r,s$ of Lemma~\ref{lem:coords} and with the permutation of $\Omega$ belonging to each
element. Figure~\ref{fig:search} shows the smallest of the searches which we need.

\begin{figure}[t]
\centering
\input{figures/fig_search}
\caption{The search with the bound $\norm g^2\le24$, used for Proposition~\ref{prop:free}. The dots are
the points $gi$. Since $\norm g^2=2\cosh d(i,gi)$, the bound is a disc around $i$, which is the point
in the centre. Each $gi$ is joined to a neighbour $gsi$ of least norm, and every path leads to the
centre. The disc contains $67$ points. The grey lines are the sides of the
quadrilaterals of Figure~\ref{fig:tiling}.}\label{fig:search}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:free}]
Apply Proposition~\ref{prop:short} with $T=5$ to $\Omega_1$ and $\Omega_2$. The search extends over the
elements with $\norm g^2\le24$, and finds that those which fix a sheet are $\pm1$ or have
$(\tr g)^2\ge5$.
\end{proof}

\section{The surfaces are not isometric}\label{sec:noniso}

\subsection{A double cover of the first surface}

\begin{definition}\label{def:double}
Let $\widehat\Omega_1=\Omega_1\times\F_2$, and let $x$ and $y$ act on $\widehat\Omega_1$ by
\[
(\omega,\epsilon)\cdot x=(\omega\cdot x,\ \epsilon+\alpha(\omega)),\qquad
(\omega,\epsilon)\cdot y=(\omega\cdot y,\ \epsilon+\beta(\omega)),
\]
where $\alpha$ and $\beta$ are the functions with values in $\F_2$ which are $1$ exactly on
\begin{align*}
\alpha:&\quad\{24,\,31,\,35,\,38\},\\
\beta:&\quad\{4,\,14,\,16,\,23,\,34,\,35,\,40,\,42,\,43,\,45,\,46,\,47\}.
\end{align*}
\end{definition}

On $\widehat\Omega_1$ the permutations $x^2$, $y^4$ and $(xy)^6$ are again trivial, so $\Delta$ acts.
The projection to $\Omega_1$ and the exchange of the two values of $\epsilon$ commute with the action.
If $\gamma\in\Gamma_1$, then
\[
(0,0)\cdot\gamma=(0,\theta(\gamma))
\]
for some $\theta(\gamma)\in\F_2$, and $\theta\colon\Gamma_1\to\F_2$ is a homomorphism (which we also
pull back to the stabilizer of $0$ in $G$).

\begin{proposition}\label{prop:long}
If $g\in G$ fixes a point of $\widehat\Omega_1$, then $g=\pm1$ or $\abs{\tr g}\ge10$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:short} with $T=100$ to $\widehat\Omega_1$. The search extends over the
elements with $\norm g^2\le784$, and finds that those which fix a point of $\widehat\Omega_1$ are
$\pm1$ or have $(\tr g)^2\ge100$.
\end{proof}

The search covers $4722$ elements up to sign, and among those which fix a point the value
$(\tr g)^2=100$ occurs, so the bound $10$ is attained.

Thus the nontrivial elements in the kernel of $\theta$ have traces of absolute value at least $10$.

\paragraph{The double cover.}
In geometric terms, the double cover of $X_1$ defined by $\theta$ has no closed geodesics shorter than
$2\arccosh5$, because a closed geodesic of length $\ell$ belongs to elements with
$\abs{\tr g}=2\cosh(\ell/2)$. The left part of Figure~\ref{fig:noniso} describes this double cover by
gluing.

\begin{figure}[t]
\centering
\begin{minipage}[t]{.49\textwidth}\centering\input{figures/fig_double}\end{minipage}\hfill
\begin{minipage}[t]{.49\textwidth}\centering% Generated by make_figures.py from Table 1. Do not edit by hand.
\begin{tikzpicture}[scale=3.42,]
\draw[horizon] (0,0) circle[radius=1];
\fill[tile] (-0.4565,-0.6847) .. controls (-0.3288,-0.5768) and (-0.1671,-0.5176) .. (-0.0000,-0.5176) .. controls (-0.1241,-0.3027) and (-0.3027,-0.1241) .. (-0.5176,0.0000) .. controls (-0.5176,-0.1671) and (-0.5768,-0.3288) .. (-0.6847,-0.4565) .. controls (-0.5684,-0.4774) and (-0.4774,-0.5684) .. (-0.4565,-0.6847) -- cycle;
\fill[tile] (0.6847,-0.4565) .. controls (0.5768,-0.3288) and (0.5176,-0.1671) .. (0.5176,-0.0000) .. controls (0.3027,-0.1241) and (0.1241,-0.3027) .. (-0.0000,-0.5176) .. controls (0.1671,-0.5176) and (0.3288,-0.5768) .. (0.4565,-0.6847) .. controls (0.4774,-0.5684) and (0.5684,-0.4774) .. (0.6847,-0.4565) -- cycle;
\fill[tile] (-0.5176,0.0000) .. controls (-0.3027,-0.1241) and (-0.1241,-0.3027) .. (-0.0000,-0.5176) .. controls (0.1241,-0.3027) and (0.3027,-0.1241) .. (0.5176,-0.0000) .. controls (0.3027,0.1241) and (0.1241,0.3027) .. (0.0000,0.5176) .. controls (-0.1241,0.3027) and (-0.3027,0.1241) .. (-0.5176,0.0000) -- cycle;
\fill[tile] (-0.6847,-0.4565) .. controls (-0.5768,-0.3288) and (-0.5176,-0.1671) .. (-0.5176,-0.0000) .. controls (-0.6306,-0.0652) and (-0.7520,-0.1145) .. (-0.8784,-0.1464) .. controls (-0.8320,-0.1942) and (-0.8252,-0.2678) .. (-0.8620,-0.3233) .. controls (-0.7817,-0.3284) and (-0.7120,-0.3807) .. (-0.6847,-0.4565) -- cycle;
\fill[tile] (0.4565,-0.6847) .. controls (0.3288,-0.5768) and (0.1671,-0.5176) .. (0.0000,-0.5176) .. controls (0.0652,-0.6306) and (0.1145,-0.7520) .. (0.1464,-0.8784) .. controls (0.1942,-0.8320) and (0.2678,-0.8252) .. (0.3233,-0.8620) .. controls (0.3284,-0.7817) and (0.3807,-0.7120) .. (0.4565,-0.6847) -- cycle;
\fill[tile] (-0.9378,0.0000) .. controls (-0.8868,-0.0294) and (-0.8623,-0.0897) .. (-0.8784,-0.1464) .. controls (-0.7520,-0.1145) and (-0.6306,-0.0652) .. (-0.5176,-0.0000) .. controls (-0.6306,0.0652) and (-0.7520,0.1145) .. (-0.8784,0.1464) .. controls (-0.8623,0.0897) and (-0.8868,0.0294) .. (-0.9378,0.0000) -- cycle;
\fill[tile] (0.0000,0.5176) .. controls (0.1241,0.3027) and (0.3027,0.1241) .. (0.5176,-0.0000) .. controls (0.5176,0.1671) and (0.5768,0.3288) .. (0.6847,0.4565) .. controls (0.5684,0.4774) and (0.4774,0.5684) .. (0.4565,0.6847) .. controls (0.3288,0.5768) and (0.1671,0.5176) .. (0.0000,0.5176) -- cycle;
\fill[tile] (-0.0000,-0.5176) .. controls (-0.0652,-0.6306) and (-0.1145,-0.7520) .. (-0.1464,-0.8784) .. controls (-0.0897,-0.8623) and (-0.0294,-0.8868) .. (-0.0000,-0.9378) .. controls (0.0294,-0.8868) and (0.0897,-0.8623) .. (0.1464,-0.8784) .. controls (0.1145,-0.7520) and (0.0652,-0.6306) .. (-0.0000,-0.5176) -- cycle;
\fill[tile] (-0.5176,0.0000) .. controls (-0.3027,0.1241) and (-0.1241,0.3027) .. (0.0000,0.5176) .. controls (-0.1671,0.5176) and (-0.3288,0.5768) .. (-0.4565,0.6847) .. controls (-0.4774,0.5684) and (-0.5684,0.4774) .. (-0.6847,0.4565) .. controls (-0.5768,0.3288) and (-0.5176,0.1671) .. (-0.5176,0.0000) -- cycle;
\fill[tile] (-0.6847,0.4565) .. controls (-0.7120,0.3807) and (-0.7817,0.3284) .. (-0.8620,0.3233) .. controls (-0.8252,0.2678) and (-0.8320,0.1942) .. (-0.8784,0.1464) .. controls (-0.7520,0.1145) and (-0.6306,0.0652) .. (-0.5176,0.0000) .. controls (-0.5176,0.1671) and (-0.5768,0.3288) .. (-0.6847,0.4565) -- cycle;
\fill[tile] (0.0000,0.9378) .. controls (-0.0294,0.8868) and (-0.0897,0.8623) .. (-0.1464,0.8784) .. controls (-0.1145,0.7520) and (-0.0652,0.6306) .. (-0.0000,0.5176) .. controls (0.0652,0.6306) and (0.1145,0.7520) .. (0.1464,0.8784) .. controls (0.0897,0.8623) and (0.0294,0.8868) .. (0.0000,0.9378) -- cycle;
\fill[tile] (0.4565,0.6847) .. controls (0.3807,0.7120) and (0.3284,0.7817) .. (0.3233,0.8620) .. controls (0.2678,0.8252) and (0.1942,0.8320) .. (0.1464,0.8784) .. controls (0.1145,0.7520) and (0.0652,0.6306) .. (0.0000,0.5176) .. controls (0.1671,0.5176) and (0.3288,0.5768) .. (0.4565,0.6847) -- cycle;
\draw[inner] (0.5176,-0.0000) .. controls (0.3027,0.1241) and (0.1241,0.3027) .. (0.0000,0.5176);
\draw[inner] (0.0000,0.5176) .. controls (-0.1241,0.3027) and (-0.3027,0.1241) .. (-0.5176,0.0000);
\draw[inner] (-0.0000,-0.5176) .. controls (-0.1241,-0.3027) and (-0.3027,-0.1241) .. (-0.5176,0.0000);
\draw[inner] (-0.5176,-0.0000) .. controls (-0.5176,-0.1671) and (-0.5768,-0.3288) .. (-0.6847,-0.4565);
\draw[inner] (0.5176,-0.0000) .. controls (0.3027,-0.1241) and (0.1241,-0.3027) .. (-0.0000,-0.5176);
\draw[inner] (0.0000,-0.5176) .. controls (0.1671,-0.5176) and (0.3288,-0.5768) .. (0.4565,-0.6847);
\draw[inner] (0.4565,0.6847) .. controls (0.3288,0.5768) and (0.1671,0.5176) .. (0.0000,0.5176);
\draw[inner] (-0.5176,-0.0000) .. controls (-0.6306,-0.0652) and (-0.7520,-0.1145) .. (-0.8784,-0.1464);
\draw[inner] (0.0000,-0.5176) .. controls (0.0652,-0.6306) and (0.1145,-0.7520) .. (0.1464,-0.8784);
\draw[inner] (-0.5176,0.0000) .. controls (-0.5176,0.1671) and (-0.5768,0.3288) .. (-0.6847,0.4565);
\draw[inner] (-0.5176,-0.0000) .. controls (-0.6306,0.0652) and (-0.7520,0.1145) .. (-0.8784,0.1464);
\draw[inner] (0.0000,0.5176) .. controls (0.0652,0.6306) and (0.1145,0.7520) .. (0.1464,0.8784);
\draw[outer] (-0.6847,-0.4565) .. controls (-0.5684,-0.4774) and (-0.4774,-0.5684) .. (-0.4565,-0.6847);
\draw[outer] (-0.4565,-0.6847) .. controls (-0.3288,-0.5768) and (-0.1671,-0.5176) .. (-0.0000,-0.5176);
\draw[outer] (0.4565,-0.6847) .. controls (0.4774,-0.5684) and (0.5684,-0.4774) .. (0.6847,-0.4565);
\draw[outer] (0.6847,-0.4565) .. controls (0.5768,-0.3288) and (0.5176,-0.1671) .. (0.5176,-0.0000);
\draw[outer] (0.5176,-0.0000) .. controls (0.5176,0.1671) and (0.5768,0.3288) .. (0.6847,0.4565);
\draw[outer] (0.6847,0.4565) .. controls (0.5684,0.4774) and (0.4774,0.5684) .. (0.4565,0.6847);
\draw[outer] (0.0000,0.5176) .. controls (-0.1671,0.5176) and (-0.3288,0.5768) .. (-0.4565,0.6847);
\draw[outer] (-0.4565,0.6847) .. controls (-0.4774,0.5684) and (-0.5684,0.4774) .. (-0.6847,0.4565);
\draw[outer] (-0.8784,-0.1464) .. controls (-0.8320,-0.1942) and (-0.8252,-0.2678) .. (-0.8620,-0.3233);
\draw[outer] (-0.8620,-0.3233) .. controls (-0.7817,-0.3284) and (-0.7120,-0.3807) .. (-0.6847,-0.4565);
\draw[outer] (0.1464,-0.8784) .. controls (0.1942,-0.8320) and (0.2678,-0.8252) .. (0.3233,-0.8620);
\draw[outer] (0.3233,-0.8620) .. controls (0.3284,-0.7817) and (0.3807,-0.7120) .. (0.4565,-0.6847);
\draw[outer] (0.4565,0.6847) .. controls (0.3807,0.7120) and (0.3284,0.7817) .. (0.3233,0.8620);
\draw[outer] (0.3233,0.8620) .. controls (0.2678,0.8252) and (0.1942,0.8320) .. (0.1464,0.8784);
\draw[outer] (-0.6847,0.4565) .. controls (-0.7120,0.3807) and (-0.7817,0.3284) .. (-0.8620,0.3233);
\draw[outer] (-0.8620,0.3233) .. controls (-0.8252,0.2678) and (-0.8320,0.1942) .. (-0.8784,0.1464);
\draw[outer] (-0.8784,0.1464) .. controls (-0.8623,0.0897) and (-0.8868,0.0294) .. (-0.9378,0.0000);
\draw[outer] (-0.9378,0.0000) .. controls (-0.8868,-0.0294) and (-0.8623,-0.0897) .. (-0.8784,-0.1464);
\draw[outer] (-0.0000,-0.5176) .. controls (-0.0652,-0.6306) and (-0.1145,-0.7520) .. (-0.1464,-0.8784);
\draw[outer] (-0.1464,-0.8784) .. controls (-0.0897,-0.8623) and (-0.0294,-0.8868) .. (-0.0000,-0.9378);
\draw[outer] (-0.0000,-0.9378) .. controls (0.0294,-0.8868) and (0.0897,-0.8623) .. (0.1464,-0.8784);
\draw[outer] (0.1464,0.8784) .. controls (0.0897,0.8623) and (0.0294,0.8868) .. (0.0000,0.9378);
\draw[outer] (0.0000,0.9378) .. controls (-0.0294,0.8868) and (-0.0897,0.8623) .. (-0.1464,0.8784);
\draw[outer] (-0.1464,0.8784) .. controls (-0.1145,0.7520) and (-0.0652,0.6306) .. (-0.0000,0.5176);
\draw[curveu] (0.0000,-0.5176) .. controls (0.1241,-0.4460) and (0.2649,-0.4082) .. (0.4082,-0.4082);
\draw[curveu] (0.4082,-0.4082) .. controls (0.5025,-0.4082) and (0.5960,-0.4246) .. (0.6847,-0.4565);
\draw[curvev] (0.4082,0.4082) .. controls (0.5025,0.4082) and (0.5960,0.4246) .. (0.6847,0.4565);
\draw[curvev] (0.0000,0.5176) .. controls (0.1241,0.4460) and (0.2649,0.4082) .. (0.4082,0.4082);
\draw[curveuv] (-0.3472,0.1157) .. controls (-0.3562,0.2153) and (-0.3766,0.3134) .. (-0.4082,0.4082);
\draw[curveuv] (-0.3420,0.0000) .. controls (-0.3420,0.0386) and (-0.3437,0.0773) .. (-0.3472,0.1157);
\draw[curveuv] (-0.3472,-0.1157) .. controls (-0.3437,-0.0773) and (-0.3420,-0.0386) .. (-0.3420,0.0000);
\draw[curveuv] (-0.4082,0.4082) .. controls (-0.4298,0.4730) and (-0.4565,0.5360) .. (-0.4881,0.5966);
\draw[curveuv] (-0.4082,-0.4082) .. controls (-0.3766,-0.3134) and (-0.3562,-0.2153) .. (-0.3472,-0.1157);
\draw[curveuv] (-0.9084,0.0233) .. controls (-0.9065,0.0157) and (-0.9056,0.0078) .. (-0.9056,0.0000);
\draw[curveuv] (-0.9056,0.0000) .. controls (-0.9056,-0.0078) and (-0.9065,-0.0157) .. (-0.9084,-0.0233);
\draw[curveuv] (-0.4881,-0.5966) .. controls (-0.4565,-0.5360) and (-0.4298,-0.4730) .. (-0.4082,-0.4082);
\node[clab,text=cu] at (.28,-.36) {$u$};
\node[clab,text=cv] at (.28,.36) {$v$};
\node[clab,text=cw] at (-.27,.12) {$uv$};
\node[clab,text=cw] at (-1.09,0) {$uv$};
\end{tikzpicture}%
\end{minipage}
\caption{Left: the double cover of $X_1$. Take two copies of the polygon of
$X_1$ in Figure~\ref{fig:surfaces}. The sides $21$ and $29$ (blue) are glued within each copy, and
every other side (copper) is glued to its partner in the other copy. Hence $\theta(\gamma)$ is the
parity of the number of copper sides which a loop $\gamma$ crosses, away from the vertices, and it is
odd for every closed geodesic of $X_1$ shorter than $2\arccosh5$. Right: the closed geodesics of $X_2$
which belong to $u$, $v$ and $uv$, in the polygon of Figure~\ref{fig:surfaces}. The first two are
diagonals of quadrilaterals and have length $2\arccosh\sqrt3$. The third has length $2\arccosh4$ and
appears in two pieces, one of them very short in the picture, at the far left.}\label{fig:noniso}
\end{figure}

\subsection{Three elements of the second group}

\begin{lemma}\label{lem:uv}
Let $u=xyxy^3xyxy^2x$ and $v=xy^3xyxy^3$ in $G$. Both fix the sheet $22$ of $\Omega_2$, and
\[
(\tr u)^2=12,\qquad(\tr v)^2=12,\qquad(\tr uv)^2=64.
\]
\end{lemma}

\begin{proof}
This is a direct computation with Table~\ref{tab:perms} and with the coordinates of
Lemma~\ref{lem:coords}.
\end{proof}

\subsection{Conclusion}

\begin{proposition}\label{prop:notisometric}
$X_1$ and $X_2$ are not isometric.
\end{proposition}

\begin{proof}
Suppose that $F\colon X_2\to X_1$ is an isometry.

\textbf{Step~1: lifting.} Since $\HH$ is simply connected and $\HH\to X_i$ is a covering and a local
isometry, $F$ lifts to an isometry of $\HH$:
\[
\begin{tikzcd}[column sep=large,row sep=normal]
\HH\arrow[r,"k"]\arrow[d]&\HH\arrow[d]\\
X_2\arrow[r,"F"]&X_1
\end{tikzcd}
\]
The isometries of $\HH$, including those which reverse the orientation, form the group $\PGL_2(\R)$, so
the lift is given by a matrix $k\in\GL_2(\R)$. It carries $\Gamma_2$ into $\Gamma_1$ by conjugation.

\textbf{Step~2: three elements of $\Gamma_1$.} Hence there are $a,b\in G$ which fix the sheet $0$ of
$\Omega_1$ and satisfy
\[
a=\pm kuk^{-1},\qquad b=\pm kvk^{-1},\qquad ab=\pm kuvk^{-1}.
\]
By Lemma~\ref{lem:uv} the squares of the traces of $a$, $b$ and $ab$ are $12$, $12$ and $64$.

\textbf{Step~3: contradiction.} These numbers lie strictly between $4$ and $100$. So by
Proposition~\ref{prop:long} none of the three elements fixes the point $(0,0)$ of $\widehat\Omega_1$.
This means that
\[
\theta(a)=\theta(b)=\theta(ab)=1,
\]
which contradicts $\theta(ab)=\theta(a)+\theta(b)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Propositions~\ref{prop:genus}, \ref{prop:isospectral} and~\ref{prop:notisometric}.
\end{proof}

\paragraph{The geometric reason.}
The three closed geodesics of $X_2$ which belong to $u$, $v$ and $uv$ are simple and disjoint, and they
bound a pair of pants; see the right part of Figure~\ref{fig:noniso}. So their classes in
$H_1(X_2;\F_2)$ add up to $0$, and a double cover of $X_2$ cannot unwrap all three of them: at least
one lifts to a closed geodesic of the same length, which is shorter than $2\arccosh5$.

\begin{remark}\label{rem:more}
The argument shows more. No isometry of $\HH$ conjugates $\Gamma_2$ into the stabilizer of any sheet of
$\Omega_1$, and the property ``some subgroup of index $2$ has no nontrivial element with
$\abs{\tr g}<10$'' holds for $\pi_1(X_1)$ and fails for $\pi_1(X_2)$. The length spectrum is determined
by the Laplace spectrum~\cite[Section~5]{Bu86}, so the difference cannot be seen in the lengths of the
closed geodesics of $X_1$ and $X_2$ themselves. It appears in the lengths on their double covers.
\end{remark}

\section{Open problems}\label{sec:open}

With Theorem~\ref{thm:main} and the examples of~\cite{Bu86,BT}, nonisometric isospectral hyperbolic
surfaces exist in every genus from $3$ on.

\begin{problem}
Are there two closed hyperbolic surfaces of genus $2$ which are isospectral and not isometric?
\end{problem}

Buser~\cite[p.~332]{Bu} conjectures that the answer is no. For variable curvature such surfaces
exist~\cite{BK}.

\begin{problem}
Does the set of surfaces of genus $3$ which are not determined by their spectrum have positive
dimension in Teichm\"uller space?
\end{problem}

Buser~\cite[Theorem~12.5.1]{Bu} proves this in every genus from $4$ on. The present
construction does not answer this, since $\Delta$ has no deformations.

\begin{problem}
Determine all pairs of nonisometric isospectral hyperbolic surfaces of genus $3$ which arise
from Theorem~\ref{thm:sunada}.
\end{problem}

\bigskip
\noindent The author acknowledges the use of AI in this work.

\end{document}